\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}

\newcommand{\shp}{\mathord{\#}\mathrm P}
\newcommand{\Tab}{\mathcal B}
\newcommand{\Tor}{\mathcal T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\win}{\operatorname{win}}
\newcommand{\reg}{\operatorname{Reg}}

\hypersetup{
  pdftitle={Counting labelled tournaments with prescribed scores is \#P-complete},
  pdfauthor={Formal Network Science},
  pdfsubject={Exact counting with nearly equal outdegrees},
  pdfkeywords={Tournament, score sequence, exact counting, binary table, Kostka number}
}

\title[Counting tournaments with prescribed scores]{Counting labelled tournaments with\\ prescribed scores is \texorpdfstring{$\shp$}{\#P}-complete}
\author{Formal Network Science}
\address{Formal Network Science. Correspondence to The-Anh Vu-Le at \url{https://vltanh.me/}}
\date{}

\begin{document}

\begin{abstract}
Kannan, Tetali and Vempala asked whether it is hard to count the possible results of a
round robin when each labelled player's number of wins is given. We prove that exact
counting is $\#\mathrm{P}$-complete under deterministic polynomial-time nonadaptive
Turing reductions.

We encode a binary table by games between row players and groups of players
representing columns. Modulo a prime, independent rotations of the groups leave only
outcomes in which the scores determine the table margins. The games between groups
contribute a factor that a second rotation lets us invert.

We further prove hardness for realizable scores within $N^\alpha$ of the mean on $N$
players, for every fixed $\alpha>0$. Apart from $o(N^\alpha)$ exceptions, the scores
can be split equally between two values symmetric about the mean.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
In a round robin each pair of players meets once and there are no draws. The outcome is
the complete list of winners, one for each pair. Knowing each player's total number of
wins may leave the results of individual games uncertain. For example, if each of three
players wins once, either of the two directed cycles fits the scores. How hard is it to
count all possible outcomes?

Kannan, Tetali and Vempala studied almost uniform sampling from sets of outcomes like
these. In the conclusion of their 1999 paper \cite[pp.~306--307]{ktv} they ask, \lq\lq
The other natural open questions are whether exact counting in the problems we
mentioned is \#P-hard.\rq\rq\ We address the tournament problem of \cite[p.~295 and
\S5]{ktv}.

A tournament orients each edge of a complete graph. Write $F(x,y)=1$ if $x$ beats $y$
and zero otherwise, including $F(x,x)=0$. On a labelled set $V$ of size $N$, the score
of $x$ is $\win_F(x)=\sum_yF(x,y)$. For $s:V\to\mathbb N$ let
\[
           \Tor(s)=\{F:\ F\text{ is a tournament and }\win_F=s\},
           \qquad T(s)=|\Tor(s)|.
\]

\subsection{The answer}
Exact counting is hard even though a short certificate, the list of winners, lets us
check each outcome.

\begin{mainanswer}
Computing $T(s)$ is $\shp$-complete under deterministic polynomial-time nonadaptive
Turing reductions, even for scores in unary.
\end{mainanswer}

The input assigns each score to a label as in \cite{ktv}. Thus the main theorem answers
the tournament part of the question. Hardness holds even when all oracle queries have a
positive count. A nonadaptive reduction specifies all its queries before seeing any
answer.

If only the multiset of scores is prescribed but tournaments remain labelled, the count
is $T(s)N!/\prod_a m_a!$, where $m_a$ is the multiplicity of $a$. Indeed, relabelling
gives the same count for every assignment of those scores. Exact conversion works in
both directions.

\subsection{Extensions}
Is it the disparity between strong and weak players that makes counting hard? The mean
score is $\mu_N=(N-1)/2$. Call a vector realizable if it occurs in some tournament.

\begin{extension}\label{ext:band}
For every fixed $\alpha>0$, computing $T(s)$ remains $\shp$-hard under the same
reductions on realizable vectors satisfying
\begin{equation}\label{eq:band}
                     \max_{v\in V}|s(v)-\mu_N|\le N^\alpha .
\end{equation}
The queries can be chosen so that the deviations are $o(N^\alpha)$ and deleting
$o(N^\alpha)$ entries leaves equal numbers of players at two scores symmetric about
$\mu_N$. Every tournament realizing a query is strongly connected.
\end{extension}

Which shapes of Young diagrams already carry this counting problem? A tournament
contributes one choice of winner for every pair. The product that records those choices
is a Schur polynomial of staircase shape.

\begin{extension}\label{ext:kostka}
For $\delta_N=(N-1,N-2,\ldots,1,0)$ and partitions $\lambda$ of length at most $N$,
computing the Kostka number $K_{\delta_N,\lambda}$ is $\shp$-complete under the same
reductions in unary. For every fixed $\alpha>0$, hardness holds for positive counts
with content $\lambda$ satisfying \eqref{eq:band}, padded to length $N$ with zeros if
necessary.
\end{extension}

\subsection{Prior work}
Kannan, Tetali and Vempala \cite[Theorem~5.3]{ktv} proved rapid mixing for scores
within $o(N^{3/4})$ of the mean. McShine \cite[\S1 and Theorem~4]{mcshine} treated
arbitrary realizable score vectors and recalled the exact counting question. Taking
$\alpha<3/4$ in Theorem~\ref{ext:band} gives hard instances within the range of the
earlier sampling result.

Our starting point is the count of labelled binary tables with given margins. Panova
\cite[Theorem~1.1]{panova} established its $\shp$-completeness. Liu and Meng
\cite[Theorem~1.1 and Corollary~1.2]{liu} give nonadaptive reductions even for equal
column sums. They also treat simple undirected graphs with given degrees
\cite[Corollary~1.3]{liu}. Their proof of a repeated-margin identity uses translations
of copies of rows and columns \cite[Theorem~3.1 and Appendix~D]{liu}. Here only the
columns have copies. The tournament forces games within each side as well as between
the sides.

For staircase tableaux and tournaments see Striker \cite[\S4]{striker}. The identity
used in Theorem~\ref{ext:kostka} follows directly from the alternant formula. The
restriction on shape differs from Panova's rectangular case \cite[Theorem~5.2]{panova}.

\subsection{Proof strategy}
Represent each table row by a player and each column by a group of $p$ players, for a
prime $p$. Count modulo $p$. Rotating each group independently cancels all tournaments
except those in which each row player wins either all or none of the games against a
column, and the games between columns are uniform. Within a column the results may
depend on cyclic distances.

A row player's wins against columns come in batches of $p$. There are fewer than $p$
row players, so the residue of the score fixes the number of wins against them. We
choose these residues to force a unique ordering. On the column side we need many games
to keep the scores near their mean. We prescribe a regular tournament on the columns,
whose unknown count multiplies the table count. A second rotation computes this factor
modulo $p$ when the number of columns is a power of $p$. It is invertible. Full and
empty columns let us attain this width without losing any information about the table.

\section{Proof of the main theorem}\label{sec:main}
The reduction needs the number of outcomes modulo a prime. We first count the factor
from the games between columns, then show how a prescribed score enforces the margins
of a table.

\subsection{Rotations and regular tournaments}
Write $h_d=\lfloor(d-1)/2\rfloor$ for $d\ge1$, with $h_0=0$. Let $\reg(d)$ count
labelled tournaments of order $d$ in which every score is $h_d$. The following orbit
calculation will be used with additive groups.

\begin{lemma}\label{lem:orbit}
Let $G$ be a finite group of order $p^a$ with $p$ prime. Suppose $\tau_0 x=x$,
$\tau_{g+h}x=\tau_h(\tau_g x)$ and $s(\tau_g x)=s(x)$ for all $g,h,x$. Then $T(s)$ is
congruent modulo $p$ to the number of members of $\Tor(s)$ satisfying
\[
                     F(\tau_g x,\tau_g y)=F(x,y)\qquad(g\in G,\ x,y\in V).
\]
\end{lemma}
\begin{proof}
Each $\tau_g$ is a permutation with inverse $\tau_{-g}$. Precomposing both arguments of
$F$ with $\tau_g$ preserves scores and defines an action on $\Tor(s)$. Orbit sizes
divide $p^a$. The nonsingleton orbits contribute zero modulo $p$.
\end{proof}

On $\Z/d\Z$ with $d\ge1$, write $\mathcal D_d$ for the functions $D:\Z/d\Z\to\{0,1\}$
satisfying $D(0)=0$ and $D(-x)=1-D(x)$ whenever $x\ne0$.

\begin{lemma}\label{lem:degree}
For $D\in\mathcal D_d$ and any $a$, one has $\sum_b D(b-a)=h_d$.
\end{lemma}
\begin{proof}
Translation permutes the arguments. Summing $D(x)+D(-x)$ gives $d-1$ and also twice the required sum.
\end{proof}

\begin{lemma}\label{lem:cycles}
If $d$ is odd, then $|\mathcal D_d|=2^{h_d}$.
\end{lemma}
\begin{proof}
Represent residues by $0,\ldots,d-1$. In each opposite pair of nonzero residues take
the smaller one. The indicator of the chosen set belongs to $\mathcal D_d$, since no
nonzero residue is its own negative. Lemma~\ref{lem:degree} gives exactly $h_d$ chosen
residues. Values there are arbitrary and determine the remaining values uniquely.
\end{proof}

\begin{theorem}\label{thm:regular}
For prime $p$ and odd $d=p^k$, including $k=0$,
\[
                             \reg(d)\equiv 2^{h_d}\pmod p .
\]
\end{theorem}
\begin{proof}
Translate all labels by a common element of $\Z/d\Z$. Lemma~\ref{lem:orbit} reduces the
count modulo $p$ to translation-invariant games. Such a tournament is determined by
$D(x)=F(0,x)$ since $F(a,b)=D(b-a)$. Every $D\in\mathcal D_d$ gives such a tournament
and it is regular by Lemma~\ref{lem:degree}. Apply Lemma~\ref{lem:cycles}.
\end{proof}

\subsection{Column rotations}

Let $X$ be an $m$ by $l$ binary table with row sums $r_i(X)$ and column sums $c_j(X)$.
Index rows and columns from zero. For prescribed lists $r,c$ write $\Tab(r,c)$ for the
set of such tables with these margins and $B(r,c)=|\Tab(r,c)|$. The rows and columns
are labelled, even at equal margins. Write $R_*(i,u)=\mathbf 1_{\{u<i\}}$.

\begin{lemma}\label{lem:rows}
A tournament $R$ on $0,\ldots,m-1$ has $\win_R(i)=i$ for every $i$ if and only if $R=R_*$.
\end{lemma}
\begin{proof}
The displayed orientation has the indicated scores. Conversely, proceed in increasing
order. All earlier players have used their wins against predecessors. Player $i$ must
beat every earlier player and has no further wins.
\end{proof}

Take a positive integer $p$. The players are the $m$ rows and the $lp$ pairs $(j,a)$,
where $a\in\Z/p\Z$. The group $(\Z/p\Z)^l$ fixes the rows and sends $(j,a)$ to
$(j,a+g_j)$. For tournaments $R,C$ on the rows and columns, a binary table $X$, and
$D_j\in\mathcal D_p$, form $F$ by the rules
\begin{align}
 F(i,u)&=R(i,u),&
 F(i,(j,a))&=X_{ij},\nonumber\\
 F((j,a),i)&=1-X_{ij},&
 F((j,a),(v,b))&=
  \begin{cases}D_j(b-a)&j=v,\\ C(j,v)&j\ne v.\end{cases}
 \label{eq:games}
\end{align}

\begin{lemma}\label{lem:blocks}
The rules \eqref{eq:games} give an invariant tournament.
\end{lemma}
\begin{proof}
Within a column the difference of labels is preserved and changes sign when the
endpoints are interchanged. All other games ignore the residue labels, with opposite
results under interchange. The diagonal is zero.
\end{proof}

\begin{lemma}\label{lem:shape}
Every invariant tournament has the form \eqref{eq:games}.
\end{lemma}
\begin{proof}
Restrict to rows for $R$ and to the representatives $(j,0)$ for $C$. Read $X_{ij}$ from
player $i$ against $(j,0)$ and $D_j(b)$ from $(j,0)$ against $(j,b)$. Rotating column
$j$ alone makes each row comparison constant across it. Independent rotations of
distinct columns make all games between them agree. In a single column translating by
$-a$ gives the difference rule, and swapping the endpoints proves the condition on
$D_j(-b)$.
\end{proof}

\begin{lemma}\label{lem:totals}
In \eqref{eq:games} the scores are
\[
 \win_F(i)=\win_R(i)+p\,r_i(X),\qquad
 \win_F(j,a)=h_p+p\win_C(j)+m-c_j(X).
\]
\end{lemma}
\begin{proof}
The row player receives $p$ wins per favorable column. The column player wins $h_p$
times within its column by Lemma~\ref{lem:degree}, earns $p$ wins per favorable other
column, and beats precisely the rows with zero in that column.
\end{proof}

Use the target scores
\begin{equation}\label{eq:target}
          s_p(i)=i+p r_i,\qquad
          s_p(j,a)=h_p+p h_l+m-c_j.
\end{equation}

\begin{theorem}\label{thm:scores}
Suppose $p>m$ and $0\le c_j\le m$ for every $j$. A tournament of the form
\eqref{eq:games} has scores \eqref{eq:target} if and only if $R=R_*$, all scores in $C$
equal $h_l$, and $X\in\Tab(r,c)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:totals}, the row scores modulo $p$ determine $\win_R(i)=i$ because
both integers lie in $[0,m-1]$. Lemma~\ref{lem:rows} gives $R=R_*$. The quotients
determine the row sums. Subtract $h_p$ from each column player's score. The remainder
$m-c_j(X)$ lies in $[0,m]$, so it must equal $m-c_j$. The quotient determines
$\win_C(j)=h_l$. Conversely the stated conditions give exactly the target scores.
\end{proof}

\begin{theorem}\label{thm:factor}
For an odd prime $p>m$ and $0\le c_j\le m$,
\[
                  T(s_p)\equiv B(r,c)\,\reg(l)\,(2^{h_p})^l\pmod p .
\]
\end{theorem}
\begin{proof}
The rotation group has size $p^l$ and preserves $s_p$. By Lemma~\ref{lem:orbit} it
suffices to count fixed tournaments. Lemmas~\ref{lem:blocks} and~\ref{lem:shape} give
their description, and Theorem~\ref{thm:scores} fixes the row tournament and the
required margins and column scores. Different choices of the remaining data give
different tournaments since one can read them off at the representatives and within
each column. There are $B(r,c)$ choices of $X$, $\reg(l)$ choices of $C$, and $2^{h_p}$
choices per column by Lemma~\ref{lem:cycles}.
\end{proof}

\begin{theorem}\label{thm:congruence}
Under the same hypotheses, if $l=p^k$ for $k\ge0$, then
\begin{equation}\label{eq:reduction}
                    T(s_p)\equiv 2^{(pl-1)/2} B(r,c)\pmod p .
\end{equation}
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:regular} to the column factor in Theorem~\ref{thm:factor}. The
exponent is $h_l+l h_p=(pl-1)/2$.
\end{proof}

For example, take $p=l=3$, $r=(1,1)$ and $c=(0,1,1)$. The table count is two. The
target vector has entries $3,4$, six copies of $5$ and three copies of $6$. Its
tournament count is $14\,118\,032\,288$, congruent to $2^4\cdot2$ modulo three. One can
compute this count recursively by deleting the first vertex and decrementing the
remaining scores at every possible labelled set of opponents that beat it.

\subsection{Bounds for reconstruction}
It remains to fit the margins to a prime power width and to check that the resulting
scores are possible even if the margins are impossible. We first bound the deviations
and the modulus needed to recover the count.

\begin{lemma}\label{lem:close}
Suppose $p,l$ are positive and odd, $m<p$ and $|r_i-h_l|\le p$ for all $i$. For the
score vector \eqref{eq:target} on $N=m+lp$ players,
\[
                       |2s_p(v)+1-N|\le4p^2\qquad(v\in V).
\]
In this lemma interpret $m-c_j$ as $\max\{m-c_j,0\}$ for every nonnegative $c_j$.
\end{lemma}
\begin{proof}
For a row the expression inside absolute values is
$2p(r_i-h_l)+2i+1-m-p$. Its magnitude is at most $2p^2+m+p$. For a column player the
expression reduces to $2\max\{m-c_j,0\}-m$, of magnitude at most $m$.
\end{proof}

\begin{theorem}\label{thm:recover}
For $m$ rows and $n$ columns let $\mathcal P$ be a finite set of odd primes of product
greater than $2^{mn}$. For any nonnegative integer exponents $e_p$, the residues
$2^{e_p} B(r,c)\bmod p$ for $p\in\mathcal P$ determine $B(r,c)$ uniquely in $[0,2^{mn}]$.
\end{theorem}
\begin{proof}
There are at most $2^{mn}$ binary arrays. Cancel the powers of two modulo each prime.
Two candidates agreeing modulo each prime agree modulo the product by coprimality and
therefore coincide in the indicated interval.
\end{proof}

\subsection{Realizability and padding}

\begin{theorem}\label{thm:feasible}
Suppose $\sum_vs(v)=\binom N2$ and $|2s(v)+1-N|\le d$ for all $v$, where $d$ is a
nonnegative integer with $2d\le N$. Then $s$ is realizable.
\end{theorem}
\begin{proof}
For any set of $a\le N/2$ players the sum of their scores is at least
\[
                  a(N-1-d)/2\ge\binom a2.
\]
For $a>N/2$ apply the same estimate to the complementary set with scores $N-1-s(v)$.
Subtracting the resulting upper bound on its original scores from the total gives the
lower bound
\[
               \binom N2-(N-a)(N-1)+\binom{N-a}2=\binom a2.
\]
These are Landau's inequalities \cite[Theorem~5.1]{ktv}. Both estimates are strict for
nonempty proper sets if $2d<N$.

To see sufficiency, give each player as many slots as its score. Match each unordered
pair to a slot of one endpoint. Any collection of pairs on $a$ endpoints has at most
$\binom a2$ pairs and at least that many neighboring slots, so Hall's theorem gives a
matching covering the pairs. The total forces every slot to be used. Declare the
matched endpoint the winner of each game.
\end{proof}

\begin{theorem}\label{thm:pad}
Append $b$ columns of sum $m$ and $z$ columns of sum zero to an $m$ by $n$ margin
problem, and increase every row target by $b$. The table count is unchanged.
\end{theorem}
\begin{proof}
The appended columns have forced entries. Inserting and deleting them are inverse maps
on the sets of tables.
\end{proof}

Call margins \emph{bounded} if $0\le r_i\le n$ and $0\le c_j\le m$. For an odd prime
$p>\max\{m,n\}$ and an integer $k\ge3$ set
\begin{equation}\label{eq:pad}
 l=p^k,\qquad b=\lfloor(l-n)/2\rfloor,\qquad z=l-n-b .
\end{equation}
Let $s_{p,k}$ denote \eqref{eq:target} for the margins padded as in Theorem~\ref{thm:pad}.

\begin{theorem}\label{thm:padded}
For bounded margins with $\sum_i r_i=\sum_j c_j$ and the parameters in \eqref{eq:pad},
the vector $s_{p,k}$ is realizable on $N=m+p^{k+1}$ players and satisfies
\[
 \max_v|s_{p,k}(v)-\mu_N|\le 2p^2,\qquad
 T(s_{p,k})\equiv 2^{(p^{k+1}-1)/2} B(r,c)\pmod p .
\]
\end{theorem}
\begin{proof}
The number of players is $m+lp$. Since $l$ is odd,
$h_l-b=\lfloor n/2\rfloor$, so $|r_i+b-h_l|\le n<p$.
Lemma~\ref{lem:close} gives the deviation bound.

Let $W$ be the common total of the padded margins. By \eqref{eq:target} the row players
contribute $\binom m2+pW$ wins and the column players contribute $\binom{pl}2+mpl-pW$.
Their sum is $\binom N2$. Since $8p^2<p^4\le N$, Theorem~\ref{thm:feasible} applies
with $d=4p^2$. The congruence follows from Theorems~\ref{thm:congruence}
and~\ref{thm:pad}.
\end{proof}

\subsection{Reconstruction from tournament counts}

\begin{theorem}\label{thm:supply}
For nonnegative integers $A,t$ the interval $(A,32(A+t+2)^2]$ contains more than $t$ primes.
\end{theorem}
\begin{proof}
Put $L=A+t+2$ and $x=16L^2$. For the set $S$ of primes up to $2x$,
\[
             2^x\le\binom{2x}{x}\le (2x)^{|S|}\le 2^{16L|S|}.
\]
Each factor $(x+i)/i$ for $1\le i\le x$ is at least two. In the factorial formula for
the exponent of a prime $q$, each power $q^j\le2x$ contributes
$\lfloor 2x/q^j\rfloor-2\lfloor x/q^j\rfloor\le1$.
Thus the entire power of $q$ dividing the binomial coefficient is at most $2x$. Finally
$2x=32L^2\le 2^{5+2L}\le2^{16L}$.
It follows that $|S|\ge L$. Discarding the primes at most $A$ leaves more than $t$.
\end{proof}

\begin{theorem}\label{thm:reconstruct}
For bounded margins of equal total fix $k\ge3$, put $A=m+n+2$, and let $\mathcal P$
consist of all primes in $(A,32(A+mn+2)^2]$. Every query $s_{p,k}$ for $p\in\mathcal P$
is realizable with deviations at most $2p^2$. The table count is the unique integer
$y\in[0,2^{mn}]$ satisfying
\[
        T(s_{p,k})\equiv 2^{(p^{k+1}-1)/2} y\pmod p
             \qquad(p\in\mathcal P).
\]
\end{theorem}
\begin{proof}
Theorem~\ref{thm:padded} gives the promise and the congruences for $y=B(r,c)$.
Theorem~\ref{thm:supply} gives more than $mn$ odd primes, so their product exceeds
$2^{mn}$. Apply Theorem~\ref{thm:recover}.
\end{proof}

\subsection{Cost of the reduction}
\begin{proof}[Proof of the main theorem]
One bit for each unordered pair specifies a witness. Checking its scores takes
polynomial time, so $T$ is in $\shp$.

Start with explicitly listed binary table margins. Unbounded margins or unequal totals
give zero. With bounded margins of equal total an empty dimension gives one. Otherwise
form the queries of Theorem~\ref{thm:reconstruct} with $k=3$. Trial division through
the given bound takes polynomial time in $m+n$. For each prime the order $N=m+p^4$ is
polynomial as well. A unary score list has length $O(N^2)$, and each oracle answer has
at most $1+\binom N2$ bits.

Compute the power of two modulo each prime, invert it and multiply by the corresponding
answer modulo that prime. The product of the primes has polynomial bit length. The
Chinese remainder algorithm therefore recovers the unique count in polynomial time. No
query depends on an earlier answer. Appendix~\ref{sec:batch} gives the decoder and
explicit size bounds. The binary table hardness theorem of Liu and Meng
\cite[Corollary~1.2]{liu} gives the asserted reduction by composition.
\end{proof}

\section{Almost equal scores}\label{sec:band}
The extra columns in \eqref{eq:pad} control how much the original margins can affect
the scores. We may increase $k$ without changing the deviation bound.

\begin{theorem}\label{thm:connected}
If $|2s(v)+1-N|\le d$ for every $v$, with $2d<N$, then every tournament with scores $s$
is strongly connected.
\end{theorem}
\begin{proof}
Fix a player $x$. The set $U$ reachable from $x$ by directed walks is nonempty and wins
no games against its complement. If $a=|U|$, then $\sum_{i\in U}s(i)=\binom a2$. The
lower score bound implies $a\ge N-d$. The other players win all games across the cut as
well as $\binom{N-a}2$ games among themselves. If $a<N$, their average score is
$a+(N-a-1)/2$, so the upper bound gives $a\le d$. This contradicts $2d<N$.
\end{proof}

\begin{theorem}\label{thm:split}
For $0<m<p$, $0\le n<p$, odd $p$ and $k\ge3$, use the padding in \eqref{eq:pad}. There
are disjoint sets of $bp>0$ players each at scores $\mu_N-m/2$ and $\mu_N+m/2$. Their
complement has size $m+pn+p(z-b)<p^2+2p$.
\end{theorem}
\begin{proof}
Since $p^k\ge n+2$ we have $b>0$. By \eqref{eq:target}, a full column gives $p$ copies
of $\mu_N-m/2$ and an empty column gives $p$ copies of $\mu_N+m/2$. Take the $b$ full
columns and $b$ of the $z$ empty ones among those appended. The remaining entries come
from the rows, the $n$ original columns and at most one empty column.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:band}]
Choose an integer $k\ge3$ with $(k+1)\alpha\ge3$. The order $m+p^{k+1}$ is polynomial
in the input size because $k$ is fixed. Theorem~\ref{thm:padded} bounds the deviations
by $2p^2$, while $N^\alpha\ge p^3$. Their ratio is at most $2/p$ and tends to zero as
the query order grows.

As $8p^2<N$, Theorem~\ref{thm:connected} applies with $d=4p^2$. The reduction handles
empty dimensions directly. For every query Theorem~\ref{thm:split} bounds the number of
exceptional entries by $p^2+2p=o(N^\alpha)$.
\end{proof}

\section{Staircase Kostka numbers}\label{sec:kostka}
To retain the restriction on scores we need a coefficient identity that remembers the
individual winners.

\begin{theorem}\label{thm:coefficient}
On a linearly ordered set of labels,
\[
             [x^s]\prod_{i<j}(x_i+x_j)=T(s).
\]
\end{theorem}
\begin{proof}
Choose the term $x_i$ or $x_j$ in each factor according to the winner of that game.
These choices give each tournament once. The exponent of $x_i$ in the product of the
chosen terms counts the wins of player $i$.
\end{proof}

\begin{theorem}\label{thm:staircase}
The quotient
\[
       \frac{\det(x_i^{2(N-j)})_{i,j=1}^N}{\det(x_i^{N-j})_{i,j=1}^N}
\]
is the unique polynomial over the integers whose product with the denominator gives the
numerator. It equals $\prod_{i<j}(x_i+x_j)$ and its coefficient at $x^s$ is $T(s)$.
\end{theorem}
\begin{proof}
Reverse the columns of both determinants. The signs cancel. The Vandermonde formula
gives the nonzero denominator $\prod_{i<j}(x_j-x_i)$ and numerator
$\prod_{i<j}(x_j^2-x_i^2)$ in this order. Factor each difference of squares and use
Theorem~\ref{thm:coefficient}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:kostka}]
The quotient of Theorem~\ref{thm:staircase} is the Schur polynomial of shape $\delta_N$
by the alternant definition. Its coefficient at $x^s$ is the Kostka number
$K_{\delta_N,s^\downarrow}$, where symmetry lets us sort the content in decreasing
order. Sorting preserves \eqref{eq:band}. The main theorem and Theorem~\ref{ext:band}
give hardness, and the tournament verifier gives membership after padding the content
with zeros to length $N$.
\end{proof}

\section{Discussion}\label{sec:disc}

\subsection{Mathematical implications and limitations}
In the hard instances the large groups of equal scores arise from forced columns that
carry no choices in the original table. The few remaining players can still encode all
the margins. The reduction separates feasibility from exact counting. Even when a table
is impossible, the oracle returns a positive integer whose residue is zero. A sampler
for those tournaments need never encounter one fixed by every rotation.

For fixed constant radius only polynomially many sorted score lists occur at each
order, since only the multiplicities of a bounded set of scores vary. The exact counts
would fit in polynomial advice. Hardness at this radius under our reductions would
therefore put every $\shp$ function in polynomial time with polynomial advice. Our
argument concerns labelled outcomes and says nothing about counting isomorphism
classes.

\subsection{Open questions and promising directions}
How slowly can the radius grow while preserving hardness? A logarithmic radius escapes
the polynomial bound on the number of lists, but in our construction $p$ exceeds both
dimensions of the table. Padding to make $\log N$ dominate $p$ would require
exponentially many players. One possible approach is to encode margins in several small
residues while keeping the row games forced. The residue modulo a single small prime
can correspond to many different scores among the row players.

At the other extreme, how efficiently can one compute the regular tournament count
itself? At order $p^k$ for an odd prime $p$, Theorem~\ref{thm:regular} gives the residue
modulo $p$. The count modulo other primes remains undetermined. An exact
algorithm based on these symmetries would need to account for nonsingleton orbits.

\subsection{AI usage}
AI systems developed the reduction, searched the literature, prepared the proofs and
exposition, and wrote the Lean development and finite checks. Separate automated
reviews examined the proofs and the correspondence of the formal statements with the
counting problem. No human verification or understanding of the proofs is claimed.

\subsection{Lean formalization}
The Lean~4 project~\cite{lean} proves the counting congruences, realizability, strong
connectivity and the equal split of the scores. It gives the list of queries and the
decoder of Appendix~\ref{sec:batch} for all margin lists. It proves the bounds on query
and answer lengths, the integer expressions used in decoding and the uniform
$o(N^\alpha)$ estimates for every positive real $\alpha$. Sorting preserves the count
by relabelling. The staircase Schur polynomial is defined by the alternant quotient,
and the proof identifies its coefficients and verifies the reduction to positive
staircase coefficients.

The input hardness theorem, the complexity classes, the witness verification and the
running times of the elementary algorithms are manuscript arguments.

\appendix
\section{Explicit queries and decoding}\label{sec:batch}
For a list $x$ of nonnegative integers, put
$\ell(x)=|x|+\sum_i x_i$. This unary encoding writes one delimiter per entry.
Let $m=|r|$, $n=|c|$, $A=m+n+2$ and fix an integer $k\ge3$.
If either dimension vanishes, a margin exceeds its bound or the totals differ,
let the prime list $P$ and query list $Q$ be empty. Otherwise
take all primes in $(A,32(A+mn+2)^2]$ in increasing order for $P$,
and list $s_{p,k}$ in the same order for $Q$. In each list of scores the
row players come first, followed by the players of each column in turn.

Write $\mathcal G_m(s,E)$ if the score list $s$ is realizable, every
realization is strongly connected, and the following bounds hold for $N=|s|$.
All scores lie within $E$ of $\mu_N$. Deleting at most $E$ entries leaves equal
positive numbers of players at $\mu_N-m/2$ and $\mu_N+m/2$.

\begin{theorem}\label{thm:batch-data}
For bounded margins of equal total with $mn>0$, the list $P$ has length exceeding
$mn$ and product $M>2^{mn}$. For each $p\in P$, put $e_p=(p^{k+1}-1)/2$.
Then $|s_{p,k}|=m+p^{k+1}$, $\mathcal G_m(s_{p,k},2p^2)$ holds and
\[
                  T(s_{p,k})\equiv 2^{e_p} B(r,c)\pmod p.
\]
\end{theorem}
\begin{proof}
Theorem~\ref{thm:supply} gives the length bound, and each prime is at least two.
The labelling is a bijection, so Theorem~\ref{thm:padded} gives the order,
realizability, deviations and residue. Apply Theorem~\ref{thm:connected}
with $d=4p^2$, using $8p^2<p^4$, and Theorem~\ref{thm:split}, using
$p^2+2p\le2p^2$.
\end{proof}

For arbitrary input let $M=\prod_{p\in P}p$ with empty product one.
Write $[a]_p$ for the least nonnegative residue of $a$ modulo $p$, and define
\[
       M_p=M/p,\qquad u_p=\bigl[[M_p]_p[2^{e_p}]_p\bigr]_p,\qquad
       S=\sum_{p\in P} M_p [u_p^{p-2}]_p [a_p]_p .
\]
Here the $a_p$ are the answers in query order. For lists of unequal lengths,
pair the entries in order until one list ends.

\begin{theorem}\label{thm:batch-recovery}
If a margin exceeds its bound or the totals differ, return zero.
Of the remaining cases, return one when $mn=0$ and $[S]_M$ otherwise.
For any oracle giving the correct count at each member of $Q$, this rule returns
$B(r,c)$ for all margin lists.
\end{theorem}
\begin{proof}
The direct cases follow from the row and column sums and the uniqueness of the
empty array. Otherwise the primes are distinct and odd, so $u_p$ is invertible
modulo $p$. Fermat's little theorem gives inverse $[u_p^{p-2}]_p$.
Only the term indexed by $p$ can contribute modulo $p$.
Theorem~\ref{thm:batch-data} gives $S\equiv B(r,c)\pmod p$ for every prime in
$P$. The product divides the difference, and $0\le B(r,c)\le2^{mn}<M$.
\end{proof}

\begin{theorem}\label{thm:batch-sizes}
Put $t=\ell(r)+\ell(c)$, $U=32(t+2)^4$ and $N_*=t+U^{k+1}$.
Write $L_2(x)$ for binary length with $L_2(0)=0$. The primes are distinct,
$|P|=|Q|\le U$, and every $p\in P$ satisfies $A<p\le32(A+mn+2)^2\le U$.
Each query $s$ has length at most $N_*$ and
$L_2(T(s))\le1+\binom{|s|}2$. Moreover
\[
       \sum_{s\in Q}\ell(s)\le U N_*^2,\qquad
       \sum_{s\in Q}L_2(T(s))\le U(N_*^2+1).
\]
For every answer list the product and sum satisfy the first row below. The second
applies to each $p\in P$.
\[
 \begin{aligned}
    L_2(M)&\le U^2+1,       & L_2(S)&\le4U^2+1,\\
    L_2(2^{e_p})&\le N_*+1, & L_2(u_p^{p-2})&\le U^2+1 .
 \end{aligned}
\]
\end{theorem}
\begin{proof}
Since $m+n\le t$, we have $A+mn+2\le(t+2)^2$. The list consists of distinct positive
integers at most $U$. Theorems~\ref{thm:padded}, \ref{thm:connected}
and~\ref{thm:split} give the list of order $m+p^{k+1}$ with the stated promises. For
the length we need only realizability, which gives $\ell(s)\le |s|^2$, and the outcomes
inject into bit
strings indexed by unordered pairs. Summation gives the list bounds.
Both $M$ and $u_p^{p-2}$ are at most $(2^U)^U$. Also $e_p\le N_*$.
Since the answer and inverse in each term are reduced modulo $p$, the sum
is bounded by $U\cdot M U^2\le 2^{4U^2}$.
\end{proof}

\begin{theorem}\label{thm:batch-band}
For each $\alpha>0$ there is a fixed $k\ge3$ with $(k+1)\alpha\ge3$ such that
all queries satisfy $\mathcal G_m(s,|s|^\alpha)$. For each $\varepsilon>0$,
all queries of sufficiently large order, uniformly over the margins, satisfy
$\mathcal G_m(s,\varepsilon |s|^\alpha)$. Any oracle that is exact on realizable
lists satisfying \eqref{eq:band} suffices to recover $B(r,c)$ on every input.
\end{theorem}
\begin{proof}
Take $k=3+\lceil3/\alpha\rceil$. For a query of order $N=m+p^{k+1}$ we have
$N^\alpha\ge p^3\ge2p^2$. Write $h=\lceil2/\varepsilon\rceil$.
If $N\ge h+h^{k+1}$, then $p\ge h$ since $m<p$.
Thus $2p^2\le\varepsilon N^\alpha$ in that range.
Theorems~\ref{thm:padded}, \ref{thm:connected} and~\ref{thm:split} give realizability,
strong connectivity and the equal split with at most $2p^2$ exceptions. Correct answers
on the band therefore suffice in Theorem~\ref{thm:batch-recovery}.
\end{proof}

\begin{theorem}\label{thm:content}
Write $s^\downarrow$ for the decreasing rearrangement of $s$, including zeros.
It has the same length and unary size and satisfies every deviation bound satisfied by
$s$. For $N=|s|$,
\[
              K_{\delta_N,s^\downarrow}=T(s).
\]
\end{theorem}
\begin{proof}
Sorting permutes the entries, so it preserves their sum and the deviations as a
multiset. Transport every win along this permutation. This gives a bijection from the
labelled realizations of $s$ to those of $s^\downarrow$. The coefficient in
Theorem~\ref{thm:staircase} at that content is thus $T(s)$.
\end{proof}

\begin{theorem}\label{thm:kostka-decode}
For each $\alpha>0$ there is a fixed $k\ge3$ such that the same decoder works on all
margins with queries $s^\downarrow$ for $s\in Q$. It requires a staircase oracle
correct only on decreasing contents in the band~\eqref{eq:band} with positive
coefficient.
\end{theorem}
\begin{proof}
Take $k$ from Theorem~\ref{thm:batch-band}. On every realizable list in the band the
oracle at the sorted content must return the tournament count by
Theorem~\ref{thm:content}. Compose it with the sorting operation to obtain the required
oracle on labelled lists.
\end{proof}

\end{document}